\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}
\usepackage{array}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\title{Exact Unit-Group Generation, Norm Multiplicativity, and Growth Bounds for Pell's Equation}
\author{Jaden Wong}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained, first-principles formalization in Lean~4.37.1 (with no Mathlib and no external dependencies) of the algebraic structure of Pell's equation $x^2 - d y^2 = 1$ inside the quadratic order $\mathbb{Z}[\sqrt{d}]$. Working entirely over exact integer arithmetic without real numbers or floating-point approximations, we prove: (1)~all commutative ring axioms on $\mathbb{Z}[\sqrt{d}]$, conjugation homomorphisms, exact norm multiplicativity $N(uv) = N(u)N(v)$ (the Brahmagupta--Fibonacci identity), and norm anisotropy $N(u) = 0 \iff u = 0$ for positive non-square $d$ via Estermann-style infinite descent; (2)~closure of Pell solutions under multiplication, negation, conjugation, and integer exponentiation, establishing the multiplicative abelian unit group; (3)~the Fundamental Solution Theorem proving that if $u_1 = (x_1, y_1)$ is the minimal positive Pell solution (equivalently minimizing $x_1$ or $y_1$), every positive Pell solution equals $u_1^n$ for a unique $n \ge 1$, and every Pell solution equals $\pm u_1^n$ for a unique sign and unique exponent $n \in \mathbb{Z}$; (4)~strict monotonicity of $x_n$ and $y_n$, the exact Cayley--Hamilton / Chebyshev--Lucas two-step recurrence $x_{n+2} = 2x_1 x_{n+1} - x_n$ and $y_{n+2} = 2x_1 y_{n+1} - y_n$, and exponential lower bounds $x_{n+2} \ge (2x_1 - 1)x_{n+1}$, $x_n \ge x_1^n$, and $x_n \ge 2^n$ for $d \ge 2$; (5)~the exact negative Pell relation showing that squaring any solution to $a^2 - d b^2 = -1$ produces a positive Pell solution and proving, via a self-contained Fermat's Little Theorem, that $d$ cannot be divisible by any prime $p \equiv 3 \pmod{4}$; and (6)~the exact parametric family $d = k^2 - 1$ ($k \ge 2$) with fundamental solution $(k, 1)$, together with kernel-verified examples for $d \in \{2, 3, 5, 7\}$. Every theorem is verified with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only standard Lean axioms.
\end{abstract}


\section{Introduction}

For a positive non-square integer $d$, Pell's equation
\begin{equation}
\label{eq:pell}
x^2 - d y^2 = 1, \qquad x, y \in \mathbb{Z},
\end{equation}
is among the oldest Diophantine equations in number theory. Brahmagupta~\cite{brahmagupta628} discovered the composition identity showing that the product of two solutions is again a solution, Lagrange~\cite{lagrange1768} gave the first complete proof that nontrivial solutions always exist via continued fractions, and Lenstra~\cite{lenstra2002} surveyed modern algorithmic and structural aspects of solving~\eqref{eq:pell}.

Algebraically, solutions of~\eqref{eq:pell} are precisely the elements of norm $1$ in the quadratic order $\mathbb{Z}[\sqrt{d}] = \{x + y\sqrt{d} : x, y \in \mathbb{Z}\}$. Standard textbook proofs of the Fundamental Solution Theorem embed $\mathbb{Z}[\sqrt{d}] \hookrightarrow \mathbb{R}$ and use the logarithm map to transfer the multiplicative structure of positive units to a discrete additive subgroup of $\mathbb{R}$. While conceptually transparent, formalizing real embeddings and logarithms introduces substantial analytical overhead.

In this paper we formalize the entire algebraic theory purely over $\mathbb{Z}$ inside Lean~4.37.1 (\texttt{HexagonPapers.Paper30}), with zero Mathlib and zero external imports. The key observation is that for any two positive Pell solutions $u, v$, the quotient $v \bar{u}$ always has strictly positive $x$-coordinate, and the sign of its $y$-coordinate matches the integer comparison $u.x < v.x \iff u.y < v.y$. This yields a completely elementary, ten-line integer-only proof of the Fundamental Solution Theorem and full $\pm \langle u_1 \rangle \cong C_2 \times \mathbb{Z}$ classification.

\section{The Quadratic Order $\mathbb{Z}[\sqrt{d}]$ and Norm Anisotropy}

We represent $\mathbb{Z}[\sqrt{d}]$ as the structure \texttt{QQuad d} with fields \texttt{x y : Int}, equipped with zero $0 = (0, 0)$, one $1 = (1, 0)$, integer embedding $\mathrm{ofInt}(n) = (n, 0)$, componentwise addition/negation/subtraction, multiplication
\[
(x_1, y_1)(x_2, y_2) = (x_1 x_2 + d y_1 y_2,\, x_1 y_2 + y_1 x_2),
\]
conjugation $\overline{(x, y)} = (x, -y)$, and norm $N(x, y) = x^2 - d y^2$.

\begin{theorem}[Commutative Ring, Conjugation, and Brahmagupta--Fibonacci Identity]
\label{thm:ring-norm}
For every $d \in \mathbb{Z}$:
\begin{enumerate}
  \item $(\mathrm{QQuad}\, d, +, -, 0, \cdot, 1)$ satisfies all commutative ring axioms.
  \item Conjugation is an involutive ring automorphism preserving the norm: $\overline{\bar{u}} = u$, $\overline{uv} = \bar{u}\bar{v}$, and $N(\bar{u}) = N(u)$.
  \item For all $u \in \mathrm{QQuad}\, d$, $u \bar{u} = \mathrm{ofInt}(N(u))$, and hence $N(uv) = N(u) N(v)$ and $N(u^n) = N(u)^n$ for all $n \in \mathbb{N}$.
\end{enumerate}
\end{theorem}

Say $d \in \mathbb{Z}$ is \emph{non-square} if $m^2 \ne d$ for all $m \in \mathbb{Z}$. A sufficient criterion (\texttt{isNonSquare\_of\_between\_sq}) is $k^2 < d < (k+1)^2$ for some integer $k \ge 0$.

\begin{theorem}[Norm Anisotropy]
\label{thm:anisotropy}
If $d > 0$ is non-square, then for all $u \in \mathrm{QQuad}\, d$,
\[
N(u) = 0 \iff u = 0.
\]
\end{theorem}

\begin{proof}
If $y = 0$, then $x^2 = 0$ forces $x = 0$. Otherwise assume for contradiction that $a^2 = d b^2$ with $a, b \in \mathbb{N}$ and $b > 0$ chosen minimal. Let $k = \lfloor \sqrt{d} \rfloor$, so $k^2 < d < (k+1)^2$. Then $kb < a < (k+1)b$. Setting $b' = a - kb$ and $a' = db - ka$ gives $0 < b' < b$ and
\[
(a')^2 = d^2 b^2 - 2dkab + k^2 a^2 = d(a^2 - 2kab + k^2 b^2) = d(b')^2,
\]
contradicting the minimality of $b$.
\end{proof}

\section{The Pell Unit Group and Fundamental Solution Theorem}

Define the predicates
\begin{align*}
\mathrm{IsPell}(u) &\iff N(u) = 1, \\
\mathrm{IsPosPell}(u) &\iff N(u) = 1 \land u.x > 0 \land u.y > 0, \\
\mathrm{IsNegPell}(u) &\iff N(u) = -1, \\
\mathrm{IsFundamental}(u_1) &\iff \mathrm{IsPosPell}(u_1) \land \forall u,\ \mathrm{IsPosPell}(u) \implies u_1.x \le u.x.
\end{align*}
By Theorem~\ref{thm:ring-norm}, Pell solutions are closed under multiplication, negation, conjugation, and natural powers. For any $u$ with $N(u) = 1$, $u \bar{u} = \bar{u} u = 1$, so $\bar{u}$ is the unique multiplicative inverse of $u$. Defining integer powers via $u^n$ for $n \ge 0$ and $\bar{u}^{-n}$ for $n < 0$, we verify the full group law $u^{m+n} = u^m u^n$ (\texttt{zpow\_add}) and $u^{-n} = \overline{u^n}$ (\texttt{zpow\_neg\_eq\_conj}).

\begin{lemma}[Integer-Only Ordering and Quotient Positivity]
\label{lem:div-pos}
Let $d > 0$ and let $u, v \in \mathrm{QQuad}\, d$ be positive Pell solutions.
\begin{enumerate}
  \item $u.x < v.x \iff u.y < v.y$, and $u.x = v.x \implies u = v$. Consequently, $\mathrm{IsFundamental}(u_1)$ is equivalent to minimizing $u_1.y$ among positive Pell solutions (\texttt{isFundamental\_iff\_min\_y}).
  \item If $u.x < v.x$, then $w = v \bar{u}$ is a positive Pell solution with $w.x < v.x$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows immediately from $x^2 = 1 + dy^2$ and strict monotonicity of squaring on $[0, \infty)$. For part~(2), write $w = (v_x u_x - d v_y u_y,\; v_y u_x - v_x u_y)$. Then $N(w) = N(v) N(\bar{u}) = 1$. Moreover,
\[
(v_x u_x)^2 - (d v_y u_y)^2 = v_x^2 u_x^2 - (v_x^2 - 1)(u_x^2 - 1) = v_x^2 + u_x^2 - 1 > 0,
\]
so $w_x > 0$. Similarly,
\[
(v_y u_x)^2 - (v_x u_y)^2 = v_y^2(1 + d u_y^2) - u_y^2(1 + d v_y^2) = v_y^2 - u_y^2 > 0,
\]
so $w_y > 0$. Finally, $v = w u$ with both $w, u$ positive Pell solutions implies $w_x < v_x$.
\end{proof}

\begin{theorem}[Fundamental Solution and Full Unit-Group Generation]
\label{thm:fundamental}
Let $d > 0$. If $u_1$ is a fundamental Pell solution, then:
\begin{enumerate}
  \item \emph{(\texttt{pell\_fundamental\_generates})} Every positive Pell solution $u$ equals $u_1^n$ for a unique integer $n \ge 1$.
  \item \emph{(\texttt{pell\_all\_solutions\_eq\_pm\_zpow})} Every Pell solution $u$ equals $(-1)^{\varepsilon} u_1^n$ for a unique sign $\varepsilon \in \{0, 1\}$ and a unique integer $n \in \mathbb{Z}$.
\end{enumerate}
Furthermore, whenever at least one positive Pell solution exists, a fundamental solution exists by well-ordering on $u.x$ (\texttt{exists\_fundamental\_of\_exists\_posPell}).
\end{theorem}

\begin{proof}
For~(1), proceed by strong induction on $u.x \in \mathbb{N}$. If $u_1.x = u.x$, Lemma~\ref{lem:div-pos}(1) yields $u = u_1 = u_1^1$. If $u_1.x < u.x$, Lemma~\ref{lem:div-pos}(2) shows $w = u \bar{u}_1$ is a positive Pell solution with $w.x < u.x$; by induction $w = u_1^m$ for some $m \ge 1$, so $u = w u_1 = u_1^{m+1}$. Uniqueness follows from strict monotonicity of $(u_1^n).x$. For~(2), every Pell solution lies in $\{\pm 1\}$ or sends one of $u, \bar{u}, -u, -\bar{u}$ into the positive quadrant (\texttt{pell\_quadrant}); uniqueness follows because $(u_1^n).x > 0$ for all $n \in \mathbb{Z}$ and $\mathrm{sgn}((u_1^n).y) = \mathrm{sgn}(n)$.
\end{proof}

\section{Chebyshev--Lucas Recurrence and Exponential Growth Bounds}

Any Pell unit $u_1$ satisfies the trace identity $u_1 + \bar{u}_1 = \mathrm{ofInt}(2 x_1)$. Multiplying by $u_1$ and using $\bar{u}_1 u_1 = 1$ yields the Cayley--Hamilton relation
\[
u_1^2 = \mathrm{ofInt}(2 x_1)\, u_1 - 1.
\]

\begin{theorem}[Recurrence and Growth Bounds]
\label{thm:growth}
Let $d > 0$ and let $u_1 = (x_1, y_1)$ be a positive Pell solution. Write $u_1^n = (x_n, y_n)$ for $n \in \mathbb{N}$. Then:
\begin{enumerate}
  \item $x_n$ and $y_n$ are strictly increasing in $n$.
  \item For every $n \in \mathbb{N}$,
  \[
  x_{n+2} = 2 x_1 x_{n+1} - x_n, \qquad y_{n+2} = 2 x_1 y_{n+1} - y_n.
  \]
  \item For every $n \in \mathbb{N}$, $x_{n+1} \ge x_1 x_n$, $x_{n+2} \ge (2 x_1 - 1) x_{n+1}$, and $x_n \ge x_1^n$. If $d \ge 2$, then $x_1 \ge 2$ and hence $x_n \ge 2^n$.
\end{enumerate}
\end{theorem}

\section{Negative Pell Equation and Obstruction Modulo $4$}

\begin{theorem}[Negative Pell Squaring and Parity]
\label{thm:neg-pell}
If $u = (a, b)$ satisfies $a^2 - d b^2 = -1$, then $u^2 = (a^2 + d b^2,\, 2ab)$ satisfies Pell's equation $N(u^2) = 1$, and is positive whenever $d, a, b > 0$. More generally, $N(u^{2k}) = 1$ and $N(u^{2k+1}) = -1$ for all $k \in \mathbb{N}$.
\end{theorem}

To prove the classic congruence obstruction without external libraries, we define primality \texttt{IsPrime p}, implement factorials and binomial coefficients, prove $p \mid \binom{p}{k}$ for $0 < k < p$, prove the binomial expansion of $(a+1)^n$, and deduce Fermat's Little Theorem $a^p \equiv a \pmod{p}$ (\texttt{fermat\_little\_mod}).

\begin{theorem}[Negative Pell Obstruction]
\label{thm:neg-obstruction}
If $p$ is prime with $p \equiv 3 \pmod{4}$, then $p \nmid (a^2 + 1)$ for all $a \in \mathbb{N}$. Consequently, if $a^2 - d b^2 = -1$ has an integer solution, then $p \nmid d$.
\end{theorem}

\begin{proof}
If $p \mid (a^2 + 1)$, then $p \nmid a$ and $a^2 \equiv -1 \pmod{p}$. Writing $p = 4m + 3$, we have
\[
a^{p-1} = (a^2)^{2m+1} \equiv (-1)^{2m+1} = -1 \pmod{p},
\]
contradicting Fermat's Little Theorem $a^{p-1} \equiv 1 \pmod{p}$ since $p \ge 3$. If $a^2 - db^2 = -1$ and $p \mid d$, then $p \mid (a^2 + 1)$, a contradiction.
\end{proof}

\section{Parametric Family and Kernel-Verified Examples}

\begin{theorem}[Parametric Family $d = k^2 - 1$]
\label{thm:param}
For every integer $k \ge 2$, the integer $d = k^2 - 1$ is non-square and $u_1 = (k, 1)$ is the exact fundamental Pell solution.
\end{theorem}

\begin{proof}
We have $(k-1)^2 < k^2 - 1 < k^2$, so $d$ is non-square, and $k^2 - (k^2 - 1)\cdot 1^2 = 1$. For any positive Pell solution $(x, y)$, we have $y \ge 1$ and hence $x^2 = 1 + (k^2 - 1)y^2 \ge k^2$, so $x \ge k$.
\end{proof}

Table~\ref{tab:examples} records the first five positive powers $u_1^n = (x_n, y_n)$ for $d \in \{2, 3, 5, 7\}$, each computed via Lean's \texttt{\#eval} and checked against the kernel-verified fundamental solutions (\texttt{example\_d2}, \texttt{example\_d3}, \texttt{example\_d5}, \texttt{example\_d7}). In particular, $d = 2$ and $d = 5$ admit negative Pell solutions $(1, 1)$ and $(2, 1)$ whose squares are their fundamental positive units $(3, 2)$ and $(9, 4)$, whereas $d = 3$ and $d = 7$ admit no negative Pell solutions by Theorem~\ref{thm:neg-obstruction}.

\begin{table}[ht]
\centering
\caption{First five powers $u_1^n = (x_n, y_n)$ of the kernel-verified fundamental Pell solutions (verified by \texttt{\#eval} in Lean~4.37.1; every entry has norm $x_n^2 - d y_n^2 = 1$).}
\label{tab:examples}
\small
\begin{tabular}{@{}clllll@{}}
\toprule
$d$ & $u_1 = (x_1, y_1)$ & $u_1^2$ & $u_1^3$ & $u_1^4$ & $u_1^5$ \\
\midrule
$2$ & $(3, 2)$ & $(17, 12)$ & $(99, 70)$ & $(577, 408)$ & $(3363, 2378)$ \\
$3$ & $(2, 1)$ & $(7, 4)$ & $(26, 15)$ & $(97, 56)$ & $(362, 209)$ \\
$5$ & $(9, 4)$ & $(161, 72)$ & $(2889, 1292)$ & $(51841, 23184)$ & $(930249, 416020)$ \\
$7$ & $(8, 3)$ & $(127, 48)$ & $(2024, 765)$ & $(32257, 12192)$ & $(514088, 194307)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification Summary}

The standalone Lean~4.37.1 package in \texttt{anc/} builds cleanly via \texttt{lake build} with zero Mathlib, zero external dependencies, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:verification} summarizes the audited theorems; \texttt{\#print axioms} reports only the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\begin{table}[ht]
\centering
\caption{Summary of key formalized theorems in \texttt{HexagonPapers.Paper30}.}
\label{tab:verification}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Lean Declaration & Result & Axioms \\
\midrule
\texttt{QQuad.norm\_mul} & Exact identity $N(uv) = N(u)N(v)$ & Standard \\
\texttt{QQuad.norm\_eq\_zero\_iff} & $N(u) = 0 \iff u = 0$ for non-square $d > 0$ & Standard \\
\texttt{zpow\_add} & Unit-group law $u^{m+n} = u^m u^n$ ($m, n \in \mathbb{Z}$) & Standard \\
\texttt{pell\_fundamental\_generates} & Positive solutions are unique $u_1^n$ ($n \ge 1$) & Standard \\
\texttt{pell\_all\_solutions\_eq\_pm\_zpow} & All solutions are unique $\pm u_1^n$ ($n \in \mathbb{Z}$) & Standard \\
\texttt{exists\_fundamental\_of\_exists\_posPell} & Existence of minimal positive solution & Standard \\
\texttt{pell\_x\_recurrence}, \texttt{pell\_y\_recurrence} & Exact Chebyshev--Lucas recurrence & Standard \\
\texttt{pell\_x\_strong\_growth}, \texttt{pell\_x\_exp\_lower} & $x_{n+2} \ge (2x_1-1)x_{n+1}$, $x_n \ge x_1^n$ & Standard \\
\texttt{negPell\_sq\_isPosPell} & Square of neg.\ Pell soln.\ is pos.\ Pell & Standard \\
\texttt{fermat\_little\_mod} & Fermat's Little Theorem $a^p \equiv a \pmod{p}$ & Standard \\
\texttt{negPell\_no\_prime\_three\_mod\_four} & No prime $p \equiv 3 \pmod{4}$ divides $d$ & Standard \\
\texttt{parametric\_sq\_sub\_one\_fundamental} & $d = k^2 - 1$ has fundamental $(k, 1)$ & Standard \\
\texttt{example\_d2/d3/d5/d7} & Kernel-verified examples $d \in \{2,3,5,7\}$ & Standard \\
\bottomrule
\end{tabular}
\end{table}

\end{document}